\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{23,73,112}
\usepackage[colorlinks=true,urlcolor=linkblue,linkcolor=linkblue,citecolor=linkblue]{hyperref}
\hypersetup{pdftitle={Characterizing relative entropy by one fixed three-point moment constraint},pdfauthor={Etsuo Kato}}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\title{\bfseries Characterizing relative entropy by one fixed three-point moment constraint}
\author{Etsuo Kato}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix three distinct real sites and one interior mean. If the relative-entropy projection also minimizes a finite convex \(f\)-divergence for every positive prior, the divergence is a nonnegative multiple of relative entropy. Neither differentiability nor uniqueness is required. A countable dense set of tests on a suitable side suffices, even with projections confined to an arbitrarily short interval next to the corresponding endpoint. Under a uniform bound on \(uf''(u)\) we determine how objective gaps control global approximation. With \(t\) proportional to the projected mass at the vanishing coordinate, a uniform gap of order \(o(t\log(e/t))\) suffices for finite error, while an arbitrarily small multiple of \(t\log(e/t)\) can fail. For subcritical logarithmic weights we obtain sharp rates for the normalized generator error. A logarithmic factor is necessary precisely when the prescribed mean is the middle site and the logarithmic exponent is positive. For unweighted gaps over all priors, finite error is guaranteed exactly when the logarithms of the normalized adjacent spacings have irrational ratio.
\end{abstract}

\section{1. The inverse problem}\label{the-inverse-problem}

How much of a projection rule determines the objective being minimized? We fix the alphabet, the statistic and its prescribed expectation once and for all. We vary the prior and observe only whether a specified point is a minimizer. On two distinct sites a feasible mean determines the distribution, so this experiment gives no information about the objective. We show that three sites suffice for every interior mean.

Translate the middle site to zero and, if necessary, reflect the sites and reverse their order so that the prescribed mean is nonnegative. Write

\[
s=(-a,0,b),\qquad a,b>0,\qquad 0\le m<b,\qquad
\lambda=\frac b{a+b},\quad \rho=\frac a{a+b},\quad
r=\frac mb,\quad d=1-r.
\]

All probability vectors are strictly positive and all logarithms are natural. Write \(\Delta_3^\circ\) for the open three-point probability simplex and \(\mu(p)=\sum_i s_i p_i\). Solving the two affine constraints gives

\[
\mathcal L_m=\{q\in\Delta_3^\circ:\mu(q)=m\}
=\{q(t)=(\lambda t,d-t,r+\rho t):0<t<d\}.
\]

For a finite convex \(f:(0,\infty)\to\mathbb R\) with \(f(1)=0\), put

\[
D_f(w\Vert p)=\sum_i p_i f(w_i/p_i),\qquad
D_{\mathrm{KL}}(w\Vert p)=\sum_i w_i\log(w_i/p_i).
\]

Let \(q^*(p)=q(t_*(p))\) be the unique minimizer of \(D_{\mathrm{KL}}(\cdot\Vert p)\) on \(\mathcal L_m\). Section 2 proves existence and uniqueness. Write \(F_p(t)=D_f(q(t)\Vert p)\) for \(0<t<d\). For \(0<T\le d\) define

\[
\mathcal P_T=\{p\in\Delta_3^\circ:\mu(p)<m,\ t_*(p)<T\}.
\]

\textbf{Theorem 1 (one fixed mean).} For any fixed \(T\in(0,d]\) the following are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  For every positive prior \(p\), the point \(q^*(p)\) minimizes \(D_f(\cdot\Vert p)\) on \(\mathcal L_m\).
\item
  The same holds for every \(p\in\mathcal P_T\).
\item
  For some \(c\ge0\) and \(A\in\mathbb R\),

  \[
  f(u)=c\,u\log u+A(u-1)\qquad(u>0).
  \]
\end{enumerate}

Thus \(D_f=cD_{\mathrm{KL}}\) on every finite alphabet. Under condition 2, uniqueness for even one tested prior forces \(c>0\).

For \(T=d\) the only restriction is \(\mu(p)<m\). Taking \(T\) small confines the projections to an arbitrarily short interval adjacent to \(q_-=0\). At \(m=0\) reflection permits either sign of the prior mean, with the corresponding endpoint restriction. For \(m>0\) the reverse inequality \(\mu(p)>m\) alone fails even without an endpoint restriction (Proposition 4). For example, at \(a=b=1\) and \(m=0\) the observed point is simply

\[
q^*(p)=\frac{(\sqrt{p_-p_+},p_0,\sqrt{p_-p_+})}
{2\sqrt{p_-p_+}+p_0}.
\]

\subsection{Related work}\label{related-work}

The geometry of information projections is classical \cite{C75}. The projection identity also appears in a period recovery problem \cite[Section 4]{K}, which motivated the present question. Shore and Johnson \cite{SJ,JS} and Csiszár \cite{C91,C08} study axioms for inference rules across families of constraints. Here the class of objectives is specified in advance, and the data consist of minimizers on one line segment. Jiao et al. \cite{J} distinguish binary and larger alphabets for sufficiency of Bregman divergences. Their characterization by simultaneous membership in the Bregman and \(f\)-divergence classes holds even on a binary alphabet. Our three-site threshold follows from the dimension of the feasible set.

Bec, Le Corre and Garivier \cite[Definitions 5--6, Definition 8, Theorem 10]{BLG} characterize KL up to positive scaling among strictly convex \(C^2\) generators. They fix a free family of statistics containing the constant one and at least one other statistic. For each finite space and each full-support reference measure, consider a moment vector realized by a positive law. Whenever the \(f\)-exponential family contains a distribution matching those moments, they require that distribution to minimize \(D_f(\mu\Vert\nu_\theta)\) over the second argument in the family for every \(\mu\) with the same moments. Here we vary the first argument over a single mean slice independent of \(f\). The prescribed minimizer is the ordinary KL projection, and Theorem 1 requires neither strict convexity nor differentiability.

Vecer \cite[Theorem 6]{V} considers every finite positive law \(P\) and positive likelihood ratio \(L\) with \(\mathbb E_P L=1\). Under the constraints \(\mathbb E_P Z=\mathbb E_P[LZ]=1\) on positive \(Z\), the requirement is that \(Z\equiv1\) also minimize \(\mathbb E_P[f(LZ)]\) after a change of numeraire. For convex \(C^1\) generators this selects \(-\log u\) up to nonnegative scaling and affine terms. In our notation the generator \(f(u)=-\log u\) gives \(D_f(w\Vert p)=D_{\mathrm{KL}}(p\Vert w)\). Vecer calls this the forward orientation because the expectation is under the fixed law \(p\). Our test fixes the sites and the mean while varying the prior.

A related arithmetic distinction occurs in the equation \(J(v)=J(Av)+J(Bv)\). Under their hypotheses Jarczyk and Misiewicz \cite[Theorem 1 in the preprint]{JM} obtain a power times a factor invariant under both dilations. Irrationality of the logarithmic ratio forces that factor to be constant. Under both hypotheses of Lemma 7, our limit satisfies \(J(\lambda v)+J(\rho v)=(\lambda+\rho)J(v)=J(v)\). Sections 5--7 derive dilation relations from projection gaps and show that the periodic obstruction can actually occur for smooth strictly convex generators.

\section{2. The range of the log likelihood ratios}\label{the-range-of-the-log-likelihood-ratios}

The normalized tilt of \(p_i\) by \(e^{\theta s_i}\) has mean strictly increasing in \(\theta\), since its derivative is the tilted variance. The limiting means are \(-a\) and \(b\). Denote the unique tilt of mean \(m\) by \(q\). Since \(\log(q_i/p_i)\) is affine in \(s_i\), its expectations under \(w\in\mathcal L_m\) and \(q\) coincide. Hence

\[
D_{\mathrm{KL}}(w\Vert p)
=D_{\mathrm{KL}}(w\Vert q)+D_{\mathrm{KL}}(q\Vert p). \tag{KL}
\]

This proves \(q=q^*(p)\) and gives \(\theta>0\) precisely when \(\mu(p)<m\).

Conversely, fix \(0<t<T\) and \(\theta>0\). Define

\[
M(\theta)=\lambda e^{a\theta}+\rho e^{-b\theta},\qquad
B(\theta)=d+r e^{-b\theta},\qquad
e^z=\sum_i q_i(t)e^{-\theta s_i}=B(\theta)+t(M(\theta)-1).
\]

Then \(p_i=q_i(t)e^{-z-\theta s_i}\) defines a prior in \(\mathcal P_T\), and the log likelihood ratios \(\log(q_i(t)/p_i)\) are

\[
x=z-a\theta,\qquad z,\qquad y=z+b\theta.
\]

In particular \(x<0<y\) by strict averaging of the three exponentials, and \(z=\lambda x+\rho y\). Strict convexity gives \(M(\theta)>1\) since \(\lambda a=\rho b\). The exact range at each \(\theta>0\) is therefore

\[
\log B(\theta)<z<\log\bigl(B(\theta)+T(M(\theta)-1)\bigr). \tag{1}
\]

Two properties of (1) drive the proof.

\begin{itemize}
\item
  \textbf{Fixed middle ratio.} Put \(\ell=\log d\). Every fixed \(z>\ell\) is available for all sufficiently large \(\theta\), because \(B(\theta)\to d\) and \(M(\theta)\to\infty\). When \(m=0\), the lower endpoint is always zero and can be approached from above.
\item
  \textbf{Arbitrary negative first ratio.} Given \(x<0\), choose \(0<t<T\) with \(\lambda t<e^x\). As \(\theta\) runs from zero to infinity,

  \[
  e^{z-a\theta}=\lambda t+(d-t)e^{-a\theta}
                +(r+\rho t)e^{-(a+b)\theta}
  \]

  decreases continuously from \(1\) to \(\lambda t\). Thus the desired \(x\) occurs with \(z>\ell\) and \(y>0\).
\end{itemize}

\section{3. A restricted Jensen equation}\label{a-restricted-jensen-equation}

The relation \(z=\lambda x+\rho y\) makes stationarity a weighted Jensen equation. Generalized Jensen equations on restricted domains have been studied, for example, outside a ball \cite[Section 3]{JMS}. Our domain consists of the pairs generated by (1). Its useful feature is that one can hold the negative argument fixed while changing the middle argument.

\textbf{Lemma 2.} Fix \(T\in(0,d]\). Let \(h:\mathbb R\to\mathbb R\) be nondecreasing and right-continuous, with \(h(0)=0\). Suppose that for every \(\theta>0\) and every \(z\) in (1),

\[
|\lambda h(z-a\theta)+\rho h(z+b\theta)-h(z)|\le\eta,\qquad \eta\ge0. \tag{2}
\]

Then \(c=\lim_{v\to\infty}h(v)/v\) exists, is finite and nonnegative, and

\[
|h(z)-cz|\le 2\eta\quad(z>\ell),\qquad
|h(x)-cx|\le C_m\eta\quad(x\in\mathbb R),
\]

where the constant \(C_m\) is independent of \(T\) and is given by

\[
C_m=
\begin{cases}
\max\{2,(1+2\rho)/\lambda\},&m=0,\\
(3+2\rho)/\lambda,&m>0.
\end{cases}
\]

\emph{Proof.} For \(m=0\) right continuity extends (2) to \(z=0\). For \(m>0\) that value is available for all sufficiently large tilts. Fix \(z>\ell\). Compare (2) at \((z,\theta)=(z,(X+z)/a)\) and \((0,X/a)\) for large \(X\). The first argument is \(-X\) in both expressions. Setting \(v=bX/a\) gives

\[
\left|\rho\bigl[h(v+z/\rho)-h(v)\bigr]-h(z)\right|\le 2\eta \tag{3}
\]

for all sufficiently large \(v\), with threshold depending on \(z\).

First take \(z>0\). Starting at any \(v_{\mathrm{start}}\) beyond this threshold, sum (3) over \(n\) successive steps of length \(z/\rho\). Then

\[
\left|\rho[h(v_{\mathrm{start}}+nz/\rho)-h(v_{\mathrm{start}})]-nh(z)\right|\le 2n\eta.
\]

Monotonicity bounds \(h(v)\) between its values at consecutive grid points, whose arguments have ratio tending to one. Thus

\[
\frac{h(z)-2\eta}{z}
\le\liminf_{v\to\infty}\frac{h(v)}v
\le\limsup_{v\to\infty}\frac{h(v)}v
\le\frac{h(z)+2\eta}{z}.
\]

One fixed \(z\) gives finiteness. Letting \(z\) grow makes the width \(4\eta/z\) tend to zero. The common limit \(c\) is nonnegative since \(h(v)\ge0\) for \(v>0\). This proves the bound for \(z>0\). For \(\ell<z<0\), sum (3) starting at \(v_{\mathrm{start}}+k|z|/\rho\) for \(k=1,\ldots,n\). The sum of the increments is \(h(v_{\mathrm{start}})-h(v_{\mathrm{start}}+n|z|/\rho)\). Divide by \(n\) and pass to the limit to obtain the same bound.

Write \(E(v)=h(v)-cv\). Inequality (2) holds unchanged for \(E\). For \(m>0\) realize any \(x<0\) by the second property of (1). Then \(\lambda|E(x)|\le\eta+2\eta+2\rho\eta\). For \(m=0\) use \(z=0\) and \(\theta=-x/a\) directly, giving \(\lambda|E(x)|\le\eta+2\rho\eta\). This proves both estimates. \(\square\)

\subsection{Proof of Theorem 1}\label{proof-of-theorem-1}

Condition 1 implies 2. Assume 2 and set

\[
h(v)=f'_+(e^v)-f'_+(1).
\]

A finite convex function on an open interval has a finite, nondecreasing, right-continuous right derivative and at most countably many points of nondifferentiability. For each fixed \(\theta>0\), outside a countable set of \(z\) in (1), \(f\) is differentiable at all three ratios. Holding the corresponding prior fixed, \(F_p\) is differentiable at its interior minimum \(t_*=t_*(p)\). Consequently

\[
0=F_p'(t_*)=\lambda h(z-a\theta)-h(z)+\rho h(z+b\theta).
\]

The constant \(f'_+(1)\) cancels because \(\lambda+\rho=1\). Approaching each admissible \(z\) from above through differentiability points gives (2) with \(\eta=0\). Lemma 2 uses no prior on the boundary. It yields \(f'_+(u)=c\log u+f'_+(1)\). Integration on compact subintervals, using local absolute continuity and \(f(1)=0\), gives condition 3 with \(A=f'_+(1)-c\). Conversely the affine term sums to zero, so the projection identity (KL) proves condition 1. For \(c=0\) every feasible point minimizes, while for \(c>0\) the minimizer is unique. \(\square\)

\textbf{Corollary 3 (countable tests).} Any dense subset of \(\mathcal P_T\) suffices in condition 2, including the rational priors in this region.

\emph{Proof.} The tilt parameter depends continuously on \(p\) by the implicit function theorem, since the derivative of the mean is positive. Thus \(q^*(p)\) and \(t_*(p)\) are continuous and \(\mathcal P_T\) is open. For each fixed competitor \(w\), both \(D_f(q^*(p)\Vert p)\) and \(D_f(w\Vert p)\) are continuous in \(p\), so the inequality passes to the limit. \(\square\)

\textbf{Proposition 4 (insufficient tests).} No finite family of priors suffices. For \(m>0\), even all priors with \(\mu(p)\ge m\) do not suffice. Both failures occur among strictly convex generators.

\emph{Proof.} If the projected ratios are uniformly bounded above, choose \(R_0>1\) larger than that bound and use \(f(u)=u\log u+(u-R_0)_+^2\), where \(v_+=\max(v,0)\). The added penalty is nonnegative and vanishes at each tested projection. This covers every finite family.

For \(\mu(p)\ge m>0\) the tilt has \(\theta\le0\), so the smallest ratio is \(q_+^*/p_+\ge q_+^*\ge r\). Use \(f(u)=u\log u+(r-u)_+^2\) instead. Each generator agrees with \(u\log u\) on an open interval and differs elsewhere, ruling out condition 3. \(\square\)

\section{4. Stability and objective gaps}\label{stability-and-objective-gaps}

We retain the parametrization of Section 1, so that the direction of differentiation is always \((\lambda,-1,\rho)\). Write \(t_*=t_*(p)\) for brevity.

\textbf{Theorem 5 (stationarity error).} Let \(f\) be finite, convex and continuously differentiable on \((0,\infty)\) with \(f(1)=0\). Suppose that for some \(0<T\le d\) and \(\eta\ge0\),

\[
|F_p'(t_*)|\le\eta\qquad(p\in\mathcal P_T).
\]

There exist \(c\ge0\) and \(A\in\mathbb R\) such that, with \(C_m\) from Lemma 2,

\[
|f(u)-cu\log u-A(u-1)|\le C_m\eta |u-1|\qquad(u>0),
\]

and for all positive probability vectors of any common finite length,

\[
|D_f(w\Vert p)-cD_{\mathrm{KL}}(w\Vert p)|\le C_m\eta\|w-p\|_1.
\]

\emph{Proof.} The derivative formula in the proof of Theorem 1 gives (2) for \(h(v)=f'(e^v)-f'(1)\). Apply Lemma 2 and integrate \(|f'(u)-c\log u-f'(1)|\le C_m\eta\) from \(1\) to \(u\), taking \(A=f'(1)-c\). Sum with weights \(p_i\) at \(u=w_i/p_i\) and use \(\sum_i p_i|w_i/p_i-1|=\|w-p\|_1\). \(\square\)

Define the objective gap and an endpoint weight by

\[
\Delta_p=F_p(t_*)-\inf_{0<t<d}F_p(t),\qquad
W(t)=t(d-t)/d.
\]

\textbf{Proposition 6 (sufficient gap bounds).} Let \(f\) be finite, convex and \(C^2\) on \((0,\infty)\) with \(f(1)=0\) and \(0\le uf''(u)\le H\) for some \(H>0\). Fix \(0<\eta\le H\) and \(0<T\le d\). Either of the following hypotheses implies both conclusions of Theorem 5.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\Delta_p\le\eta^2 W(t_*)/(4H)\) for every \(p\in\mathcal P_T\).
\item
  \(\Delta_p\le\eta^2 t_* /(8H)\) for every \(p\in\mathcal P_T\).
\end{enumerate}

\emph{Proof.} Twice differentiating and using the curvature bound gives

\[
F_p''(t)=\sum_i\frac{q_i'(t)^2}{p_i}f''(q_i(t)/p_i)
\le H\left(\frac{\lambda}{t}+\frac1{d-t}+\frac{\rho^2}{r+\rho t}\right)
\le\frac H{W(t)}.
\]

Put \(W_*=W(t_*)\) and \(\sigma=\eta W_* /(2H)\). Since \(W_*\le\min(t_*,d-t_*)\), both steps of length \(\sigma\) stay inside the interval. For \(|v|\le \sigma\), the bound \(|W'|\le1\) gives \(W(t_*+v)\ge W_*-\sigma\ge W_*/2\). Taylor\textquotesingle s inequality in the descending direction now yields

\[
\Delta_p\ge \sigma|F_p'(t_*)|-H\sigma^2/W_*.
\]

Under hypothesis 1 substitution gives \(|F_p'(t_*)|\le\eta\). Under hypothesis 2 restrict to \(\mathcal P_{\min(T,d/2)}\), where \(W(t_*)\ge t_*/2\), and apply the first argument. Theorem 5 has the same constant for every positive cutoff. \(\square\)

When \(m=0\), the first weight is \(t_*(1-t_*)\). The second hypothesis dispenses with decay at the other endpoint. Since \(q_-^*=\lambda t_*\), the relevant small quantity is the projected mass at the leftmost site.

\section{5. From bounded gaps to a dilation limit}\label{from-bounded-gaps-to-a-dilation-limit}

Throughout Sections 5--9 assume \(f(1)=0\), \(f\in C^2(0,\infty)\) and \(0\le uf''(u)\le H\) for a fixed \(H>0\). In the counterexamples of Theorems 8 and 9 we use \(H=3/2\) for convenience. Multiplying the generator by a positive constant scales the gap and curvature together and preserves failure of finite approximation, so any prescribed \(H>0\) can be accommodated by adjusting the tolerance before scaling. Write \(P=\log(1/\rho)\) and \(Q=\log(1/\lambda)\). Set

\[
h(v)=f'(e^v)-f'(1),\qquad D_p=F_p'(t_*),\qquad L(t)=\log(e/t).
\]

Thus \(h\) is nondecreasing, \(H\)-Lipschitz and zero at zero. To distinguish finite approximation from a bound that tends to zero, define

\[
\mathcal E_c(f)=\sup_{u>0,\ u\ne1}
\frac{|f(u)-cu\log u-(f'(1)-c)(u-1)|}{|u-1|}.
\]

Finiteness for this affine coefficient is equivalent to finiteness for any other one. As in Theorem 5, \(\mathcal E_c(f)\) bounds the divergence error divided by \(\|w-p\|_1\) for every distinct pair. For \(0\le c\le H\), integration gives

\[
\mathcal E_c(f)\le
\max\left\{\sup_{v\ge0}|h(v)-cv|,\ H+c\right\}, \tag{4}
\]

since for \(0<u<1\) the average of \(|\log \xi|\) on \([u,1]\) is at most one. Thus failure of finite approximation can only arise at large ratios.

\textbf{Lemma 7 (one fixed projection).} Fix \(\tau\in(0,d)\). Suppose \(\Delta_p\) is uniformly bounded over priors with \(t_*=\tau\) and \(\theta>0\). Then there exists a nondecreasing \(H\)-Lipschitz function \(J\) on \([0,\infty)\) such that

\[
J(v)=\lim_{n\to\infty}\rho^n h(v/\rho^n),\qquad
J(v)=\rho J(v/\rho),\qquad
\sup_{v\ge0}|h(v)-J(v)|<\infty. \tag{5}
\]

If the same gap bound holds for \(\theta<0\) at this projection, then \(J(v)=\lambda J(v/\lambda)\) as well.

\emph{Proof.} For \(0<\sigma\le W(t_*)/2\) the Taylor estimate in Proposition 6 gives

\[
|D_p|\le \Delta_p/\sigma+H\sigma/W(t_*). \tag{6}
\]

At \(t_*=\tau\) this bounds \(D_p\) uniformly. If the gap bound tends to zero then the derivative bound tends to zero too, by first fixing a small \(\sigma\) and then shrinking the gap.

Use the inverse construction of Section 2 with \(t=\tau\). For \(\theta>0\), \(z\) runs through every positive value by continuity, since it starts at zero and tends to infinity. The first ratio satisfies \(\log(\lambda\tau)\le x<0\), and \(y=(z-\lambda x)/\rho\). The identity

\[
D_p=\lambda h(x)+\rho h(y)-h(z) \tag{7}
\]

and Lipschitz continuity give \(|\rho h(z/\rho)-h(z)|\le C\) for all \(z\ge0\), with \(C\) independent of \(z\). Consecutive terms in (5) differ by at most \(C\rho^n\). Summation proves uniform convergence and the bound \(C/(1-\rho)\). The other properties follow by passage to the limit.

For \(\theta<0\) the same normalization formula is valid. Now \(z\) again attains every positive value, \(\log(r+\rho\tau)\le y<0\) and \(x=(z-\rho y)/\lambda\). This gives \(|\lambda h(z/\lambda)-h(z)|\le C'\) for \(z\ge0\). Substitute \(z=v/\rho^n\), multiply by \(\rho^n\) and let \(n\to\infty\). \(\square\)

\section{6. The one-sided logarithmic threshold}\label{the-one-sided-logarithmic-threshold}

\textbf{Theorem 8.} Suppose for some \(T\in(0,d]\) and finite nonnegative function \(R\) on \((0,T)\) that

\[
\Delta_p\le t_* R(t_*)\quad(p\in\mathcal P_T),\qquad
R(t)=o(L(t))\quad(t\downarrow0). \tag{8}
\]

Then \(\mathcal E_c(f)<\infty\) for some \(c\in[0,H]\). Conversely, for every \(\varepsilon>0\) there is a smooth generator with \(1\le uf''(u)\le 3/2\) such that

\[
\Delta_p\le\varepsilon t_* L(t_*)\qquad(p\in\mathcal P_d), \tag{9}
\]

yet \(\mathcal E_c(f)=\infty\) for every \(c\). Even the absolute divergence error is unbounded on binary pairs for each \(c\).

\emph{Proof of sufficiency.} Apply Lemma 7 at any \(\tau<T\). We show that \(J\) is additive. For \(t_*\le d/2\), (6) with \(\sigma=W(t_*)/2\) yields

\[
|D_p|\le 4R(t_*)+H/2.
\]

Fix \(U,V>0\) and put \(K_n=\rho^{-n}\). In two tests take the same first log ratio \(x=-K_n\rho U/\lambda\) and choose the middle log ratios \(z=K_n\rho V\) and \(z=1\), respectively. To see that both tests are available for large \(n\), set \(\theta=(z-x)/a\) and compute

\[
t_*=\frac{e^z-B(\theta)}{M(\theta)-1}
=e^x\frac{1-B(\theta)e^{-z}}{\lambda+\rho e^{-(a+b)\theta}-e^{-a\theta}}.
\]

The fraction tends to a positive finite number in each test. Hence \(0<t_*<T\) eventually, \(L(t_*)=-x+O(1)\), and (8) gives \(D_p=o(K_n)\) in each case. The two last log ratios are \(K_n(U+V)\) and \(K_n U+1/\rho\). Subtract (7) for the two tests and divide by \(K_n\). The negative argument cancels. By (5) and the Lipschitz bound, the limit gives

\[
\rho[J(U+V)-J(U)]=J(\rho V)=\rho J(V).
\]

Thus \(J(v)=cv\) for \(0\le c\le H\). Equations (4) and (5) prove the assertion. \(\square\)

\subsection{A periodic perturbation at the threshold}\label{a-periodic-perturbation-at-the-threshold}

\emph{Proof of the converse.} Choose a smooth nonconstant \(P\)-periodic function \(\omega\) with \(\omega\ge0\) and \(\omega+\omega'\ge0\), for instance by adding a sufficiently large constant to a sine wave. Choose a smooth nondecreasing cutoff \(\chi\) equal to zero on \((-\infty,1/2]\) and one on \([1,\infty)\). Define

\[
G(v)=
\begin{cases}
\chi(v)v\,\omega(\log v),&v>0,\\
0,&v\le0,
\end{cases}
\qquad h(v)=v+\delta G(v),\qquad
f(u)=\int_1^u [1+h(\log \xi)]\,d\xi.
\]

We have \(0\le G'\le B_G<\infty\) by the product rule and periodicity. Choose \(\delta>0\) with \(\delta B_G\le1/2\). Then \(uf''(u)=h'(\log u)\) has the required bounds. Moreover \(\rho G(v/\rho)-G(v)\ge0\) by monotonicity of the cutoff, and this difference vanishes outside \((0,1)\). Denote its supremum by \(C_0\).

For \(\theta>0\) put \(\zeta=-x>0\). Then \(y=(z+\lambda\zeta)/\rho\). Since \(G(x)=0\), (7) gives

\[
0\le D_p=\delta[\rho G(y)-G(z)]
\le\delta(C_0+\lambda B_G\zeta),\qquad
\lambda t_*=p_-e^{-\zeta}\le e^{-\zeta}. \tag{10}
\]

For any convex \(F_p\) with \(D_p\ge0\), the supporting line at \(t_*\) gives \(\Delta_p\le t_*D_p\). Since \(\zeta\le\log(1/(\lambda t_*))\), (10) implies (9) upon decreasing \(\delta\).

Integration by parts and boundedness of \(h'\) give

\[
e^{-v}f(e^v)=1+h(v)-e^{-v}-e^{-v}\int_0^v e^\xi h'(\xi)\,d\xi
=h(v)+O(1)\qquad(v\to\infty).
\]

For any \(c\) choose a phase \(\phi\) with \(1-c+\delta\omega(\phi)\ne0\). Along \(v_n=\exp(\phi+nP)\) the absolute difference \(|h(v_n)-cv_n|\) grows proportionally to \(v_n\). Division by \(e^{v_n}\) in the generator estimate rules out every finite error constant. For \(\tilde w=(1/2,1/2)\) and \(\tilde p=(e^{-v_n}/2,1-e^{-v_n}/2)\) the first coordinate contributes \((h(v_n)-cv_n)/2+O(1)\) to the divergence difference. The other ratio tends to \(1/2\), so its contribution stays bounded. \(\square\)

\textbf{Consequences.} For gaps bounded by \(\varepsilon t_*L(t_*)^\beta\), every \(\beta<1\) suffices for finite approximation and every \(\beta\ge1\) admits counterexamples for arbitrarily small \(\varepsilon>0\). This also recovers the power threshold. For \(\gamma\ge1\) the weight \(t^\gamma\) is at most \(t\), whereas for \(\gamma<1\) the function \(t^{1-\gamma}L(t)\) is bounded on \((0,d)\). Rescaling the tolerance in (9) therefore gives counterexamples for each \(\gamma<1\).

\section{7. Unweighted gaps on both sides}\label{unweighted-gaps-on-both-sides}

\textbf{Theorem 9 (two-sided tests).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(Q/P\) is irrational, a uniformly bounded gap over all positive priors implies \(\mathcal E_c(f)<\infty\) for some \(c\in[0,H]\). For this finite bound it suffices to test both signs of the tilt at a single fixed projection \(t_*=\tau\in(0,d)\).
\item
  If \(Q/P\) is rational, for every \(\varepsilon>0\) there is a smooth generator with \(1\le uf''(u)\le3/2\) and \(\Delta_p\le\varepsilon\) for all positive priors, with the same failures of approximation as in Theorem 8.
\end{enumerate}

\emph{Proof.} In the first case, Lemma 7 gives a continuous function \(v\mapsto J(v)\) with both dilation identities. Hence \(u\mapsto e^{-u}J(e^u)\) has periods \(P\) and \(Q\). Their integer span is dense in \(\mathbb R\), so continuity forces constancy. Apply (4) and (5).

In the second case choose a positive common unit \(P_0\) such that \(P\) and \(Q\) are integer multiples of \(P_0\). Use the construction of Theorem 8 with a nonconstant \(P_0\)-periodic \(\omega\). For \(\theta>0\) the bound follows from (9) and \(tL(t)\le1\) on \((0,1]\). For \(\theta<0\) put \(\zeta=-y>0\). Then \(x=(z+\rho\zeta)/\lambda\). As \(Q\) is also a period, the same cutoff argument gives

\[
0\le D_p\le\delta(C_1+\rho B_G\zeta),\qquad
\rho t_*\le r+\rho t_*=p_+ e^{-\zeta}\le e^{-\zeta},
\]

where \(C_1=\sup_v[\lambda G(v/\lambda)-G(v)]<\infty\). Again \(\Delta_p\le t_* D_p\) is uniformly \(O(\delta)\). At \(\theta=0\) Jensen\textquotesingle s inequality gives \(\Delta_p=0\). Decreasing \(\delta\) proves the claim. \(\square\)

For equally spaced sites \(Q/P=1\), so the counterexample applies. If \(a:b=1:2\), then \(Q/P=\log(3/2)/\log 3\) is irrational, since a positive integer power of \(3/2\) cannot be an integer power of \(3\). The distinction depends only on the sites.

\section{8. Vanishing tolerances}\label{vanishing-tolerances}

The finite bound from (4) alone need not be small. The next result uses the full testing regions to control the approximation error as the tolerance decreases.

\textbf{Corollary 10.} Fix the geometry and \(H\). Let \(f_j\) satisfy the assumptions of Section 5 with this common \(H\), and let \(\varepsilon_j\downarrow0\). Suppose either

\begin{itemize}
\tightlist
\item
  \(\Delta_{p,j}\le\varepsilon_j t_*R(t_*)\) on \(\mathcal P_T\) for fixed \(T\) and a fixed nonnegative finite \(R(t)=o(L(t))\), or
\item
  \(Q/P\) is irrational and \(\Delta_{p,j}\le\varepsilon_j\) for every positive prior.
\end{itemize}

Then for the slopes \(c_j\) supplied by Theorem 8 or 9 we have \(\mathcal E_{c_j}(f_j)\to0\).

\emph{Proof.} Choose a common \(\tau<T\) in the first case and any \(\tau\in(0,d)\) in the second. Write \(h_j(v)=f_j'(e^v)-f_j'(1)\) and \(E_j(v)=h_j(v)-c_jv\). Lemma 7 and the proofs of Theorems 8 and 9 give

\[
J_j(v)=c_jv,\qquad \sup_{j,\ v\ge0}|E_j(v)|<\infty.
\]

Indeed, at \(\tau\) the gap bounds are uniform in \(j\), so (6) and the common Lipschitz bound give a common constant in (5).

Every subsequence has a further subsequence on which \(c_j\to c\) and \(h_j\) converges locally uniformly on \(\mathbb R\) to a nondecreasing \(h_\infty\), by compactness and the common Lipschitz bound. For each fixed tested prior, (6) gives \(D_{p,j}\to0\). Equation (7) and Lemma 2 with zero defect therefore give \(h_\infty(v)=c'v\) on the whole line. The uniform bound on \(E_j\) for \(v\ge0\) forces \(c'=c\). Thus \(E_j\to0\) locally uniformly for the full sequence.

At \(t_*=\tau\) and \(\theta>0\), every \(z>0\) occurs and \(x\in[\log(\lambda\tau),0]\). By (6), \(D_{p,j}\to0\) uniformly on these tests. In (7) the linear terms cancel. Taking the supremum over \(z>0\) yields

\[
(1-\rho)\sup_{v\ge0}|E_j(v)|
\le \sup_{t_*=\tau,\ \theta>0}|D_{p,j}|
+\lambda\sup_{\log(\lambda\tau)\le v\le0}|E_j(v)|\longrightarrow0.
\]

For \(1/2\le u<1\) use local uniform convergence on \([\log(1/2),0]\). For \(0<u<1/2\), bound the normalized error by \(2\int_0^1|E_j(\log \xi)|\,d\xi\), which tends to zero by domination by \(2H|\log \xi|\) inside the integral. Integration on \(u>1\) uses the positive half-line estimate just proved. \(\square\)

\section{9. Sharp rates for logarithmic weights}\label{sharp-rates-for-logarithmic-weights}

\textbf{Proposition 11.} Under the assumptions of Section 5, fix \(0\le\beta<1\), \(0<T\le d\) and \(0<\varepsilon\le H/e\). Suppose

\[
\Delta_p\le\varepsilon t_*L(t_*)^\beta\qquad(p\in\mathcal P_T).
\]

For the slope \(c\) of Theorem 8 there is a constant \(C\) depending only on \(a,b,m,T,\beta\) such that

\[
\mathcal E_c(f)\le C\sqrt{H\varepsilon}
\begin{cases}
1,&m>0,\\
(\log(H/\varepsilon))^{\beta/2},&m=0.
\end{cases} \tag{11}
\]

Both rates in (11) are sharp in order as \(\varepsilon/H\downarrow0\). The square-root example below covers \(m>0\) and \(\beta=0\). Proposition 12 supplies the remaining lower bound.

\emph{Proof.} Put \(\eta=\sqrt{H\varepsilon}\), \(v_0=\sqrt{\varepsilon/H}\), and \(E(v)=h(v)-cv\). Two facts are important here. First, \(E\) is \(H\)-Lipschitz since \(0\le h'\le H\) and \(0\le c\le H\). Second, \(E\) is bounded on \([0,\infty)\) by (5) and the linearity of \(J\) proved in Theorem 8. We will use finiteness of this bound before estimating its size. Constants denoted by \(C\) may change from line to line.

\textbf{From gaps to derivatives.} In (6) take the smaller of \(\sqrt{\Delta_p W(t_*)/H}\) and \(W(t_*)/2\), using a limit for a zero gap. For \(t_*\le d/2\) this gives

\[
|D_p|\le\max\{2\sqrt{2}\,\eta L(t_*)^{\beta/2},\,8\varepsilon L(t_*)^\beta\}
\le 8\eta L(t_*)^\beta. \tag{12}
\]

Indeed, when the step is capped, \(\Delta_p\ge HW(t_*)/4\) and the bound is \(4\Delta_p/W(t_*)\).

\textbf{A fixed negative argument.} Take \(x=-\zeta\) with \(\zeta>0\), so \(\theta=(z+\zeta)/a\) and \(y=(z+\lambda \zeta)/\rho\). The formula in the proof of Theorem 8 reads

\[
t_*=e^{-\zeta}\frac{1-B(\theta)e^{-z}}
{\lambda+\rho e^{-(a+b)\theta}-e^{-a\theta}}. \tag{13}
\]

Set \(z_0=0\) for \(m>0\) and \(z_0=1\) for \(m=0\). For all \(\zeta\ge \zeta_0\) and \(z\ge z_0\), with \(\zeta_0\) sufficiently large, \(t_*\) lies between two positive constant multiples of \(e^{-\zeta}\) and is less than \(\min(T,d/2)\). Indeed, the denominator tends uniformly to \(\lambda\), and the numerator is at least \(r(1-e^{-b \zeta/a})\) for \(m>0\) and \(1-e^{-1}\) for \(m=0\). Increase \(\zeta_0\) so that \(\lambda \zeta_0/\rho\ge1\). By (12), \(|D_p|\le C\eta(1+\zeta)^\beta\) on this region.

Fix \(\zeta=\zeta_0\) and put \(\kappa=E(-\zeta_0)\). Since the affine terms cancel in (7),

\[
E(z)-\kappa=\rho[E(y)-\kappa]-D_p.
\]

Here \(y\ge z_0\). Taking the finite supremum over \(z\ge z_0\) and absorbing the factor \(\rho<1\) gives

\[
\sup_{z\ge z_0}|E(z)-\kappa|\le C\eta. \tag{14}
\]

For \(m>0\), \(E(0)=0\) immediately gives \(|\kappa|\le C\eta\).

\textbf{The middle-site case.} Suppose \(m=0\) and write \(\Lambda=(\log(H/\varepsilon))^{\beta/2}\). Keep \(\zeta=\zeta_0\) and take \(v_0\le z\le1\). In (13) the numerator is \(1-e^{-z}\), comparable to \(z\). The same upper bound on \(t_*\) remains valid by the choice of a sufficiently large \(\zeta_0\), and \(L(t_*)\le C\log(H/\varepsilon)\). The first bound in (12) gives \(|D_p|\le C\eta\Lambda\) since \(v_0\Lambda\) is bounded. As \(y\ge1\), (14) and the preceding identity yield \(|E(z)-\kappa|\le C\eta\Lambda\). On \([0,v_0]\) we have \(|E(z)|\le Hv_0=\eta\). Comparing at \(v_0\) bounds \(|\kappa|\) by \(C\eta\Lambda\).

\textbf{Negative arguments.} Write \(A_*=\eta\) for \(m>0\) and \(A_*=\eta\Lambda\) for \(m=0\). We have proved \(\sup_{v\ge0}|E(v)|\le CA_*\). Taking \(z=z_0\) in (7) gives \(|E(-\zeta)|\le CA_*(1+\zeta)^\beta\) for \(\zeta\ge \zeta_0\).

To cover \(-\zeta_0<x<0\), fix \(0<\tau<\min(T,d/2)\) with \(\lambda\tau<e^{-\zeta_0}\). Section 2 realizes each such \(x\) at \(t_*=\tau\), and (12) gives \(|D_p|\le C\eta\). The last argument \(y\) is positive. If \(m>0\), the middle argument \(z\) may be negative, but is bounded below by some \(z_{\min}>\log d\). Indeed \(B(\theta)+\tau(M(\theta)-1)>d\) for every \(\theta\ge0\) and tends to infinity. For \(z\in[z_{\min},0]\) choose a single sufficiently large \(\zeta_1\ge \zeta_0\) in (13). The numerator tends uniformly to \(1-de^{-z}>0\), so these tests have \(t_*\) bounded away from zero and below \(\min(T,d/2)\), with \(y>0\). The estimate already proved at \(-\zeta_1\) and (7) now give \(|E(z)|\le CA_*\). Returning to \(t_*=\tau\) in (7) gives \(|E(x)|\le CA_*\) in both cases.

Integrating the resulting estimates proves (11), since \((1+|\log \xi|)^\beta\le1+|\log \xi|\) has average at most two on \([u,1]\) for \(0<u<1\). \(\square\)

\textbf{Sharpness of the square-root term.} Fix a nonzero nonnegative smooth \(\psi\) supported in \((1,2)\) and set

\[
h(v)=\tfrac H2 v+\delta\psi(v),\qquad
f(u)=\int_1^u h(\log \xi)\,d\xi,\qquad
\delta=\nu\sqrt{H\varepsilon}.
\]

For sufficiently small fixed \(\nu>0\) we have \(H/4\le h'\le3H/4\) and \(|D_p|\le2\delta\|\psi\|_\infty\). The first coordinate alone gives \(F_p''(t)\ge k/t\) with \(k=\lambda H/4\). A supporting line for \(F_p(t)-kt\log t\) gives

\[
F_p(t)-F_p(t_*)\ge D_p(t-t_*)+
k[t\log(t/t_*)-t+t_*].
\]

Minimizing the right side over \(t>0\) at \(t_*e^{-D_p/k}\) yields

\[
\Delta_p\le kt_*(e^{-D_p/k}-1+D_p/k)
\le t_*D_p^2 e^{|D_p|/k}/(2k). \tag{15}
\]

Both inequalities in (15) hold for any generator with \(uf''(u)\ge H/4\), since the same curvature argument applies. For this example \(|D_p|/k\le C\nu\) and \(D_p^2/k\le C\nu^2\varepsilon\), so \(\Delta_p\le\varepsilon t_*\) after decreasing \(\nu\) independently of \(H,\varepsilon\). The only slope giving finite error is \(H/2\), since \(h(v)=Hv/2\) for \(v\ge2\). At \(u=e^2\) the normalized error is \(\delta\int_1^{e^2}\psi(\log \xi)\,d\xi/(e^2-1)\), a positive constant times \(\sqrt{H\varepsilon}\). This proves sharpness whenever (11) has no logarithmic factor.

\textbf{Proposition 12 (necessity of the logarithmic factor).} Let \(m=0\) and \(0<\beta<1\). There is a constant \(c_1>0\) depending only on \(a,b,\beta\) such that for every \(H>0\) and \(0<\varepsilon\le H/e\) there is a smooth generator with \(f(1)=0\) satisfying

\[
\frac H4\le uf''(u)\le\frac{3H}4,\qquad
\Delta_p\le\varepsilon t_*L(t_*)^\beta\quad(p\in\mathcal P_1),
\]

yet

\[
\inf_{c\in\mathbb R}\mathcal E_c(f)
\ge c_1\sqrt{H\varepsilon}\,(\log(H/\varepsilon))^{\beta/2}. \tag{16}
\]

In particular the lower bound applies for every cutoff \(T\le1\).

\emph{Proof.} At small positive tilts the two outer log ratios are of order \(\theta\) in magnitude, while the middle one is of order \(t_*\theta^2\). We choose the perturbation on the negative half-line to cancel the doubling of the logarithmic scale caused by this square.

Put \(\alpha=\beta/2\), \(v_0=\sqrt{\varepsilon/H}\), \(N=\log(1/v_0)\ge1/2\) and \(\delta=\nu\sqrt{H\varepsilon}\), with \(0<\nu\le1\) to be fixed. Choose a smooth nondecreasing cutoff \(\chi_0\) equal to zero on \((-\infty,0]\) and one on \([1,\infty)\). Set \(\Phi(l)=N^\alpha\chi_0(l/N)\). Its derivative is uniformly bounded because \(N\ge1/2\), and

\[
|\Phi(l)-\Phi(l')|\le C N^\alpha\min\{1,|l-l'|/N\}
\le C|l-l'|^\alpha.
\]

Here and below \(C\) is independent of \(H,\varepsilon,\nu\). With \(l=\log(1/|v|)\) for \(v\ne0\), set

\[
g(v)=
\begin{cases}
\Phi(l),&v>0,\\
[\Phi(2l)-\rho\Phi(l)]/\lambda,&v<0,\\
N^\alpha,&v=0,
\end{cases}
\qquad
h(v)=\frac H2v+\delta[N^\alpha-g(v)],\qquad
f(u)=\int_1^u h(\log \xi)\,d\xi.
\]

Since \(\lambda+\rho=1\), \(g\) equals \(N^\alpha\) throughout \(|v|\le v_0\) and vanishes for \(|v|\ge1\). Thus \(g\) is smooth, \(h(0)=0\) and \(|g'|\le C/v_0\). As \(\delta/v_0=\nu H\), small enough \(\nu\) gives the claimed bounds on \(uf''(u)=h'(\log u)\).

Write \(t=t_*\) and \(S=\log(1/t)\). By (7),

\[
D_p=\delta[g(z)-\rho g(y)-\lambda g(x)].
\]

For \(0<\theta\le1\) we have \(M(\theta)-1\asymp\theta^2\) by Taylor\textquotesingle s theorem and \(M'(0)=0\). Thus \(z=\log(1+t(M(\theta)-1))\asymp t\theta^2\) and \(y=z+b\theta\asymp\theta\). Also

\[
1-e^x=(1-t)(1-e^{-a\theta})+\rho t(1-e^{-(a+b)\theta})\asymp\theta,
\]

so \(|x|\asymp\theta\) since \(-a\le x<0\). All comparisons are uniform in \(t\). With \(l_0=\log(1/\theta)\), the bounded derivative of \(\Phi\) now gives

\[
g(z)=\Phi(2l_0+S)+O(1),\qquad
\rho g(y)+\lambda g(x)=\Phi(2l_0)+O(1).
\]

The uniform Hölder bound yields \(|D_p|\le C\delta(1+S)^\alpha\). For \(\theta\ge1\) the same identity for \(1-e^x\) bounds \(|x|\) away from zero, and \(y\ge b\). Thus \(g(x),g(y)\) are bounded uniformly. Since \(M\) is increasing here, concavity of the logarithm gives \(z\ge t\log M(1)\), so \(g(z)\le C(1+S)^\alpha\) as well.

Finally \(\|g\|_\infty\le C N^\alpha\) gives \(|D_p|/k\le C\nu e^{-N}N^\alpha\) with \(k=\lambda H/4\). Applying (15) with \(2\alpha=\beta\) gives \(\Delta_p\le C\nu^2\varepsilon t L(t)^\beta\). Fixing \(\nu\) sufficiently small proves the gap bound.

For \(v\ge1\) we have \(h(v)=Hv/2+\delta N^\alpha\), so only \(c=H/2\) gives finite error. For this slope the derivative error is nonnegative on \(v\ge0\) and constant on \(v\ge1\). Evaluating at \(u=e^2\) gives

\[
\mathcal E_{H/2}(f)\ge\frac{e^2-e}{e^2-1}\,\delta N^\alpha.
\]

Since \(N=\tfrac12\log(H/\varepsilon)\), this proves (16). \(\square\)

The order persists if the affine coefficient in the definition of \(\mathcal E_c\) is optimized. Shifting it by \(A\) gives limiting normalized error \(|A|\) at \(u=1\) and decreases the error at \(e^2\) by at most \(|A|\). The larger of these two errors is at least half the lower bound just obtained.

\section{10. Scope}\label{scope}

Theorem 1 identifies the objective within the class of \(f\)-divergences. Strictly increasing transformations of arbitrary losses preserve their minimizers. The single projection in Theorem 9 suffices for finite approximation only. All ratios there are bounded below by the smallest coordinate of \(q(\tau)\), so a penalty below that level is invisible.

Propositions 11 and 12 determine the optimal orders for the normalized generator error under the one-sided logarithmic gap bounds. The constants may depend on the fixed geometry, so the off-center estimate need not be uniform as \(m\) approaches zero. Open questions include the optimal constants in Lemma 2 and rates for the two-sided unweighted regime of Corollary 10.

\begingroup
\small\raggedright

\endgroup
\section{AI assistance}\label{ai-assistance}

OpenAI ChatGPT (GPT-6.3 Astra) developed the mathematical arguments and drafted and revised the manuscript. Google Gemini 3.1 Pro and Anthropic Claude Opus 5.6 reviewed successive drafts. The Claude reports contributed the increment argument, the extension to interior means, the periodic perturbation, the logarithmic threshold, the rationality criterion, the rate estimates in Proposition 11 and the logarithmic lower-bound construction in Proposition 12. ChatGPT developed the common dilation limit proof, the general little-o condition, the vanishing-tolerance argument, the fixed-argument proof of (14) and the rescaled cutoff used in Proposition 12.
\end{document}